\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1.15in]{geometry}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\G}{\mathbb{G}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Sg}{\mathfrak{S}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\bq}{\mathbf{q}}
\newcommand{\br}{\mathbf{r}}
\newcommand{\den}{\operatorname{den}}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\Sol}{\operatorname{Sol}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\nn}[1]{\Vert #1\Vert}

\title{The fourth moment of reduced residues in short intervals}
\author{Nour Eddine Nouar}
\address{Independent researcher}
\email{im.nouar.noureddine@gmail.com}
\date{December 2026}

\begin{document}

\begin{abstract}
Let $m_k(q;h)$ be the $k$-th centred moment of the number of reduced residues modulo $q$ in an interval of length $h$, $P=q/\varphi(q)$, and $V_k(q;h)=P^{k}m_k(q;h)/q$. Montgomery and Soundararajan proved that $V_4=3V_2^2+O\big(h^{2-1/28}P^{18}\big)$. We prove the exact identity
\[
V_4(q;h)-3V_2(q;h)^2=hP^3+7P^2C_2+6PC_3+C_4,
\]
in which $C_2$, $C_3$, $C_4$ are connected sums of singular series over the primes dividing $q$, with $C_2,C_3\ll h(\log2h)^{O(1)}$ and $C_4\ll_\epsilon h^{1+\epsilon}$ for every $\epsilon>0$. Hence $V_4-3V_2^2\ll_\epsilon hP^3+h^{1+\epsilon}$ uniformly in $q$ and $h$, with optimal exponents, and the sums $R_k(h)$ of singular series over $k$-tuples in $[1,h]$ satisfy $R_4(h)=3R_2(h)^2+O_\epsilon(h^{1+\epsilon})$, while the error term of Montgomery and Soundararajan was $h^{2-1/28+\epsilon}$. The moments are sums over the solutions of $\sum_ia_i/q_i\in\Z$ in reduced fractions. Denominators with large common factors are treated by counting lattice points, organised by a graph of greatest common divisors, and by summing over the common factors; small denominators lead to rational points of small height on Cayley's cubic surface, counted by Heath-Brown's theorem. As a by-product, the number of solutions of $a_1/q_1+\dots+a_4/q_4=0$ with $0<|a_i|\le n$, $q_i\le Q$ and no vanishing sum of two terms is at most $(n^3Q)^{1+\epsilon}$, which is sharp up to the factor $(n^3Q)^\epsilon$ when $n\ge3$.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

\subsection*{Moments of reduced residues}
For integers $q\ge1$, $h\ge1$ and $k\ge1$ let
\[
m_k(q;h)=\sum_{n=1}^{q}\Big(\sum_{\substack{1\le m\le h\\(m+n,q)=1}}1-\frac{\varphi(q)}{q}\,h\Big)^{k}
\]
be the $k$-th centred moment of the number of reduced residues modulo $q$ in an interval of length $h$. Write $e(\alpha)=e^{2\pi i\alpha}$ and $E(\alpha)=\sum_{m=1}^{h}e(m\alpha)$, and put
\begin{equation}\label{eq:Vk}
V_k(q;h)=\sum_{\substack{q_1,\dots,q_k\mid q\\ q_i>1}}\ \prod_{i=1}^{k}\frac{\mu(q_i)}{\varphi(q_i)}\sum_{\substack{1\le a_i\le q_i,\ (a_i,q_i)=1\\ \sum_i a_i/q_i\in\Z}}\ \prod_{i=1}^{k}E\Big(\frac{a_i}{q_i}\Big).
\end{equation}
By a lemma of Montgomery and Vaughan \cite[Lemma~2]{MV} (see \cite[(10)--(12)]{MS04}, and Lemma~\ref{lem:Y} below),
\begin{equation}\label{eq:mV}
m_k(q;h)=q\Big(\frac{\varphi(q)}{q}\Big)^{k}V_k(q;h).
\end{equation}
Refining the estimates of \cite{MV}, Montgomery and Soundararajan \cite[Theorem~1]{MS04} obtained the asymptotic formula
\begin{equation}\label{eq:MS1}
V_k(q;h)=\mu_kV_2(q;h)^{k/2}+O_k\Big(h^{k/2-1/(7k)}\Big(\frac{q}{\varphi(q)}\Big)^{2^k+k/2}\Big),
\end{equation}
where $\mu_k=1\cdot3\cdots(k-1)$ for even $k$ and $\mu_k=0$ for odd $k$. For odd $k$, Bloom and Kuperberg \cite[Theorem~1]{BK} replaced the exponent $k/2-1/(7k)$ of $h$ by $(k-1)/2$, up to a power of $\log h$; for odd moments see also \cite{K21}, \cite{Gor} and \cite{dlB24}. In \cite[Section~4.2]{BK} it is said that ``the methods of this paper do not appear to help with the lower order terms for even moments'', and that better error terms for even moments would have applications to primes in short intervals \cite{MS04} and to squarefree numbers in short intervals \cite{GMR}.

This paper treats $k=4$. Throughout, $P=P(q)=q/\varphi(q)$. For a finite set $\cD$ of integers and an integer $q\ge1$ let
\begin{equation}\label{eq:Sgq}
\Sg(\cD;q)=\prod_{p\mid q}\Big(1-\frac1p\Big)^{-|\cD|}\Big(1-\frac{\nu_p(\cD)}{p}\Big),\qquad \Sg_0(\cD;q)=\sum_{\mathcal J\subseteq\cD}(-1)^{|\cD\setminus\mathcal J|}\,\Sg(\mathcal J;q),
\end{equation}
where $\nu_p(\cD)$ is the number of residue classes modulo $p$ occupied by $\cD$ and $\Sg(\emptyset;q)=1$; thus $\Sg(\cD;q)=\sum_{\mathcal J\subseteq\cD}\Sg_0(\mathcal J;q)$. Let
\[
R_k(h;q)=\sum_{\substack{1\le d_1,\dots,d_k\le h\\ d_i\ \text{distinct}}}\Sg_0(\{d_1,\dots,d_k\};q),
\]
and
\begin{equation}\label{eq:Cj}
\begin{gathered}
C_2(h;q)=R_2(h;q)-h,\qquad C_3(h;q)=R_3(h;q)-6R_2(h;q)+2h,\\
C_4(h;q)=R_4(h;q)-3R_2(h;q)^2-12R_3(h;q)+36R_2(h;q)-6h.
\end{gathered}
\end{equation}
These are connected sums of the singular series truncated at the primes dividing $q$; up to the factor $P^j$, $C_j(h;q)$ is the $j$-th factorial cumulant of the number of reduced residues modulo $q$ in a random interval of length $h$ (Remark~\ref{rem:factorial}).

\begin{theorem}\label{thm:main}
For all integers $q>1$ and $h\ge2$,
\[
V_4(q;h)-3V_2(q;h)^2=hP^3+7P^2\,C_2(h;q)+6P\,C_3(h;q)+C_4(h;q),
\]
and, for every $\epsilon>0$,
\[
|C_2(h;q)|\ll h(1+\log h)^2,\qquad|C_3(h;q)|\ll h(1+\log h)^{48},\qquad|C_4(h;q)|\ll_\epsilon h^{1+\epsilon}.
\]
Consequently $|V_4(q;h)-3V_2(q;h)^2|\ll_\epsilon hP^3+h^{1+\epsilon}$.
\end{theorem}

The first assertion is an exact identity (Lemma~\ref{lem:cumulant}). The exponent $3$ of $P$ in the last bound is optimal: for fixed $h$ one has $V_4-3V_2^2=hP^3+O_h(P^2)$ (Proposition~\ref{prop:P3}). The exponent $1$ of $h$ is optimal as well, even when $P$ is bounded: there are moduli with $2\le P\le3$ for which $V_4-3V_2^2\le-h$ (Proposition~\ref{prop:sharph}). If $P\ge h^\delta$ for a fixed $\delta>0$, Theorem~\ref{thm:main} gives $V_4-3V_2^2\sim hP^3$ as $h\to\infty$. For $k=4$ the error term of \eqref{eq:MS1} is $h^{2-1/28}P^{18}$, so that Theorem~\ref{thm:main} improves \eqref{eq:MS1} for $k=4$ in every range of $q$.

The proof has two parts. The analytic part, in Sections~\ref{sec:prelim} to~\ref{sec:proof}, is the bound $|V_4-3V_2^2|\ll_\epsilon h^{1+\epsilon}P^{176}$ of Proposition~\ref{prop:old}, in which the exponent $176$ comes from a crude estimate of an Euler product (Lemma~\ref{lem:euler}). The identity and a truncation of $q$ at the primes up to $h^5$ (Lemma~\ref{lem:trunc}) then reduce Theorem~\ref{thm:main} to moduli with $P\ll\log h$, for which $P^{176}=h^{o(1)}$; the primes of $q$ above $h^5$ enter only through the identity.

In \eqref{eq:Vk} the terms with a $q_i$ that is not squarefree vanish, so that $V_k(q;h)=V_k(q';h)$ for the largest squarefree divisor $q'$ of $q$, and $P(q)=P(q')$, $R_k(h;q)=R_k(h;q')$; hence it suffices to prove Theorem~\ref{thm:main} for squarefree $q$. Likewise $m_k(q;h)=(q/q')\,m_k(q';h)$, because the condition $(m+n,q)=1$ depends only on $n$ modulo $q'$; so \eqref{eq:mV} for $q$ follows from \eqref{eq:mV} for $q'$, which is proved in Lemma~\ref{lem:Y}. By \eqref{eq:mV} the theorem is a statement about the moments.

\begin{corollary}\label{cor:moments}
For all integers $q>1$ and $h\ge2$, and every $\epsilon>0$,
\[
m_4(q;h)=\frac{3\,m_2(q;h)^2}{q}+O_\epsilon\Big(\varphi(q)\,h+q\Big(\frac{\varphi(q)}{q}\Big)^{4}h^{1+\epsilon}\Big).
\]
\end{corollary}

\subsection*{Sums of singular series}
When the product in \eqref{eq:Sgq} is extended over all primes we write $\Sg(\cD)$ and $\Sg_0(\cD)$; the product converges, $\Sg(\cD)$ is the singular series of the Hardy--Littlewood conjecture for the tuple $\cD$, and $\Sg(\cD)=\sum_{\mathcal J\subseteq\cD}\Sg_0(\mathcal J)$, as in \cite[(6)]{MS04}. (In \cite[(5)]{MS04} the sign is printed as $(-1)^{|\mathcal J|}$; the two agree for even $|\cD|$, and the sign used here is the one for which the inversion formula holds for every $\cD$.) Following \cite{MS04}, let
\[
R_k(h)=\sum_{\substack{1\le d_1,\dots,d_k\le h\\ d_i\ \text{distinct}}}\Sg_0(\{d_1,\dots,d_k\}).
\]
On a strong form of the Hardy--Littlewood prime tuple conjecture, quantitative and uniform, these sums govern the moments of $\psi(x+h)-\psi(x)-h$; see \cite{MS04}, and \cite{K21} for the odd moments. Montgomery and Soundararajan \cite[Theorem~2 and (16)]{MS04} proved that
\begin{equation}\label{eq:MS2}
R_k(h)=\mu_k(-h\log h+Ah)^{k/2}+O_k\big(h^{k/2-1/(7k)+\epsilon}\big),\qquad R_2(h)=-h\log h+Ah+O\big(h^{1/2+\epsilon}\big),
\end{equation}
with $A=2-C_0-\log2\pi$, $C_0$ being Euler's constant. For odd $k$, upper bounds of the conjectured order of magnitude, up to a power of $\log h$, are proved in \cite[Theorem~2]{BK}, and de la Bret\`eche \cite{dlB24} obtained an asymptotic formula for $R_3(h)$.

\begin{corollary}\label{cor:R4}
For every $\epsilon>0$ and every integer $h\ge2$,
\[
R_4(h)=3R_2(h)^2+O_\epsilon\big(h^{1+\epsilon}\big).
\]
Consequently $R_4(h)=3(-h\log h+Ah)^2+O_\epsilon(h^{3/2+\epsilon})$.
\end{corollary}

In the second formula the error term, which was $h^{2-1/28+\epsilon}$ in \eqref{eq:MS2}, is now the one inherited from the error term of $R_2(h)$ in \eqref{eq:MS2}; the first formula does not involve it.\footnote{An asymptotic formula for $R_k(h)$ with error term $O(h^{(k-1)/2+\epsilon})$ is quoted for every $k$ in \cite{Par}, with references to \cite{MS04} and \cite{BK}. For even $k$ an error term of this size is not stated in those papers; for $k=4$ it is the second assertion of Corollary~\ref{cor:R4}.} Corollary~\ref{cor:R4} is the bound for $C_4(h;q)$ in Theorem~\ref{thm:main} for $q=\prod_{p\le h^5}p$: by the definitions \eqref{eq:Cj} and a truncation (Lemma~\ref{lem:trunc}), $R_4(h)-3R_2(h)^2$ differs from $C_4(h;q)+12R_3(h;q)-36R_2(h;q)+6h$ by $O(1)$ for this $q$, and $R_2(h;q)$, $R_3(h;q)$ are bounded by means of $C_2(h;q)$ and $C_3(h;q)$.

\subsection*{Adding fractions}
The count of four fractions used in the proof is of independent interest, and we state it here.

\begin{theorem}\label{thm:fractions}
Let $n_i\ge1$ and $Q_i\ge1$ be real numbers, $1\le i\le4$, and $B=\max_iQ_i\prod_{j\ne i}n_j$. For every $\epsilon>0$ the number of $(a,q)\in\Z^4\times\mathbb N^4$ with
\[
0<|a_i|\le n_i,\qquad q_i\le Q_i,\qquad\sum_{i=1}^{4}\frac{a_i}{q_i}=0,\qquad\frac{a_i}{q_i}+\frac{a_j}{q_j}\ne0\ \ (i\ne j)
\]
is $\ll_\epsilon B^{1+\epsilon}$. In particular, for $n_i=n$ and $Q_i=Q$ it is $\ll_\epsilon(n^3Q)^{1+\epsilon}$.
\end{theorem}

No coprimality condition is imposed. For four terms the condition that no two terms cancel means that no proper subsum vanishes (non-degeneracy in the sense of \cite[Section~4.1]{BK}, where in addition $(a_i,q_i)=1$), since a vanishing sum of three terms would force the fourth term to vanish. In the balanced case the bound is sharp up to the factor $(n^3Q)^\epsilon$: for $n\ge3$ the solutions
\[
\frac{a_1}{q}+\frac{a_2}{q}+\frac{a_3}{q}-\frac{a_1+a_2+a_3}{q}=0,\qquad1\le q\le Q,\quad1\le a_1,a_2,a_3\le n/3,
\]
satisfy all the conditions (each sum of two terms is $\pm(a_i+a_j)/q\ne0$), and there are $\lfloor n/3\rfloor^3\lfloor Q\rfloor\ge n^3Q/432$ of them; if $q$ is restricted to the primes in $(n,Q]$, the fractions are reduced, and for $Q\ge2n$ there are still $\gg n^3Q/\log Q$ solutions.

For unit numerators, $n_i=1$, Theorem~\ref{thm:fractions} is a weak form of Heath-Brown's theorem on Cayley's cubic surface \cite{HB}, which is mentioned in \cite[Section~1.3]{BK} as the case $n=1$, $k=4$ of the counting problem for $k$ fractions; Zhao \cite{Zh} has announced an asymptotic formula for that count (for sums of unit fractions see also \cite{KK1,KK2}). For an odd number $k$ of fractions with $(a_i,q_i)=1$, Bloom and Kuperberg conjecture that the number of non-degenerate solutions with $|a_i|\le n\le Q$ and $q_i\le Q$ is $\ll(\log Q)^{O(1)}n^{k-1}Q$ \cite[Conjecture~1]{BK}; the order $n^{k-1}Q$ comes from a heuristic which they attribute to Browning. Theorem~\ref{thm:fractions} gives a bound of this shape for $k=4$, a case not covered by that conjecture, up to the factor $B^\epsilon$, without coprimality conditions and in boxes of arbitrary shape. For $k=3$ the bound $\ll(\log Q)^{O(1)}n^2Q$ is due to Blomer and Br\"udern \cite[Lemma~3]{BB}, under slightly different coprimality conditions (see \cite[Section~1.3]{BK}); for $n=Q$ asymptotic formulae are known, for instance \cite{BBS} for $k=3$ and \cite{De} for every $k$, under coprimality conditions different from those above (see \cite[Section~1.3]{BK}). Bounds for linear equations in fractions are often not uniform in the numerators, which play the role of coefficients; estimates uniform in the coefficients are called desirable by Konyagin and Korolev \cite[Remark~2]{KK2}, and the lack of such uniformity is noted as an obstacle to applications by Afifurrahman, Kuperberg, Ostafe and Shparlinski \cite[Remark~3.9]{AKOS}. In Theorem~\ref{thm:fractions} the numerators enter only through the box. The proof (Section~\ref{sec:four}) maps a solution to the integer point $X_i=q_i\prod_{j\ne i}a_j$ of Cayley's cubic surface, of height at most $B$, and applies Heath-Brown's upper bound; the same algebraic step occurs, with one numerator different from $1$, in the work of Elsholtz and Tao on the Erd\H{o}s--Straus equation \cite{ET}, and, for two and three terms, in \cite[proof of Lemma~3.7]{AKOS}.

\subsection*{The method}
Let $q$ be squarefree. By \eqref{eq:Vk}, $V_4(q;h)$ is a sum over the quadruples of reduced fractions $a_i/q_i$, $1<q_i\mid q$, whose sum is an integer, and $|E(\alpha)|\le F(\alpha):=\min(h,1/\nn{\alpha})$, where $\nn{\alpha}$ is the distance from $\alpha$ to the nearest integer. The quadruples in which the denominators are equal in two pairs, with opposite fractions in each pair, give $3V_2^2$ up to an admissible error (Lemma~\ref{lem:22}). The other quadruples in which two denominators coincide are reduced to triples of fractions (Lemma~\ref{lem:coinc}). The main task is to bound
\begin{equation}\label{eq:TD}
T_D(q)=\sum_{\substack{1<q_1,\dots,q_4\mid q\\ \text{pairwise distinct}}}\ \prod_{i}\frac1{\varphi(q_i)}\sum_{\substack{(a_i,q_i)=1\\ \sum a_i/q_i\in\Z}}\ \prod_{i}F\Big(\frac{a_i}{q_i}\Big)
\end{equation}
by $h^{1+\epsilon}P^{O(1)}$ without any condition on the size of $q$. Two regimes occur.

If the denominators have large common factors, the numerators with $|a_i|\le q_i/r_i$ are the points of a lattice of rank three in a box, and their number is at most a constant times the volume divided by the determinant as soon as the box contains three independent lattice vectors (Lemma~\ref{lem:lattice}). The vectors available are those supported on two coordinates, $(q_i/\gamma,-q_j/\gamma)$ with $\gamma=(q_i,q_j)$, and they lie in the box when $\gamma\ge\max(r_i,r_j)$. We therefore attach to the denominators the graph $\Gamma$ in which $i$ and $j$ are joined when $(q_i,q_j)\ge2h$. If $\Gamma$ has a component with at least three vertices, the lattice point count applies (Section~\ref{sec:distinct}, Case~I), and the sum over the denominators is an Euler product over the primes dividing $q$, which is at most a power of $P$ (Lemma~\ref{lem:euler}(iv)).

If every component of $\Gamma$ has at most two vertices, the indices fall into two pairs $\{1,2\}$, $\{3,4\}$ with $(q_i,q_j)<2h$ across the pairs. Then $q_1=gu_1$, $q_2=gu_2$, $q_3=g'u_3$, $q_4=g'u_4$ with $u_i<4h^2$, where $g$ is composed of the primes dividing $q_1q_2$ only. Lattice vectors supported on two coordinates do not suffice here, and the denominators of this kind are not few; but the fractions with denominator $g$ can be summed directly when $g\ge h$ (Lemma~\ref{lem:peel}). After this step either a sum with complete Euler products remains, or the remaining denominators are smaller than a power of $h$. For three fractions with small denominators an elementary count suffices (Lemma~\ref{lem:three}; it is the case of three fractions of \cite[Theorem~4]{BK}, for squarefree denominators and with explicit constants). For four fractions with small denominators, a solution of $\sum a_i/q_i=0$ in which no two terms cancel gives the integer point $X_i=q_i\prod_{j\ne i}a_j$ of Cayley's cubic surface $1/X_1+1/X_2+1/X_3+1/X_4=0$, outside its lines, of height at most $\max_iQ_i\prod_{j\ne i}n_j$ when $q_i\le Q_i$ and $|a_i|\le n_i$; the number of such points is bounded by a theorem of Heath-Brown \cite{HB} (Theorem~\ref{thm:fractions}).

\subsection*{Limits of the method}
In Theorem~\ref{thm:main} the factor $h^\epsilon$ is lost in two places: in the passage from the points of the cubic surface back to the fractions, where the divisor bound is used, and in a factor $3^{\omega(w)}$ in one sub-case of Section~\ref{sec:distinct}. Since absolute values are taken in \eqref{eq:TD}, the method gives upper bounds only, and it does not give the order of magnitude of $C_4(h;q)$ or of $R_4-3R_2^2$. The bounds for small denominators do not depend on $q$, so that Theorem~\ref{thm:main} is not sharp when $q$ has few prime factors; for instance $|V_4-3V_2^2|\le2$ when $q$ is prime (Remark~\ref{rem:prime}).

\subsection*{Conventions}
From Section~\ref{sec:prelim} to Section~\ref{sec:proof}, $q>1$ is a fixed squarefree integer, $h\ge2$ an integer, and $P=q/\varphi(q)$. Implied constants are absolute, except that those in $\ll_\epsilon$ depend on $\epsilon$; in particular none depends on $q$ or $h$. Logarithms are natural, and $\omega(n)$ and $\tau(n)$ denote the number of prime factors and of divisors of $n$.

\section{Preliminaries}\label{sec:prelim}

\subsection*{Fractions}
Let $\G=\frac1q\Z/\Z$. Since $q$ is squarefree, $\G=\bigoplus_{p\mid q}\G_p$ with $\G_p=\frac1p\Z/\Z$; write $x_p$ for the component of $x\in\G$ in $\G_p$, and $\den(x)=\prod_{x_p\ne0}p$ for the denominator of $x$ in lowest terms. For $d\mid q$ let $\cF(d)=\{x\in\G:\den(x)=d\}$, the set of the $\varphi(d)$ reduced fractions with denominator $d$; if $d=d'd''$ then $\cF(d)=\cF(d')+\cF(d'')$, each element being a sum in exactly one way. Put $\nu(x)=1/\varphi(\den x)$.

A \emph{solution of length $k$} is a vector $x=(x_1,\dots,x_k)$ of non-zero elements of $\G$ with $\sum_ix_i=0$; its \emph{denominator vector} is $\bq=(\den x_1,\dots,\den x_k)$. For a vector $\bq=(q_1,\dots,q_k)$ of divisors of $q$ put
\begin{gather*}
\Sol(\bq)=\Big\{x:\ x_i\in\cF(q_i),\ \sum_ix_i=0\Big\},\qquad S(\bq)=\sum_{x\in\Sol(\bq)}\prod_iF(x_i),\\
\lambda(\bq)=\prod_i\frac1{\varphi(q_i)},\qquad L(\bq)=\lcm(q_1,\dots,q_k).
\end{gather*}
In this notation \eqref{eq:Vk} reads
\begin{equation}\label{eq:Vsol}
V_k(q;h)=\sum_{x\ \text{of length}\ k}\ \prod_{i=1}^{k}\mu(\den x_i)\,\nu(x_i)\,E(x_i),
\end{equation}
the sum being over all solutions of length $k$, and $|E(x)|=|\sin\pi hx/\sin\pi x|\le F(x)$ for $x\ne0$.

For a solution $x$ and a prime $p$ we have $\sum_i(x_i)_p=0$, so $p$ divides none or at least two of the $q_i$. A vector $\bq$ with this property for every prime is called \emph{admissible}; thus $\Sol(\bq)=\emptyset$ unless $\bq$ is admissible. The following decomposition is immediate from $\G=\bigoplus\G_p$.

\begin{lemma}\label{lem:dec}
Let $x$ be a solution with denominator vector $\bq$ and $\mathcal P$ a set of primes dividing $q$. Put $\alpha_i=\sum_{p\in\mathcal P}(x_i)_p$ and $y_i=x_i-\alpha_i$. Then $\sum_i\alpha_i=0$, $\sum_iy_i=0$, $\den(\alpha_i)=\prod_{p\in\mathcal P,\,p\mid q_i}p$, $\den(y_i)=q_i/\den(\alpha_i)$, and $x$ is determined by $(\alpha,y)$.
\end{lemma}

\subsection*{The graph and the shells}
For a vector $\bq$ of length $3$ or $4$ let $\Gamma(\bq)$ be the graph on the set of indices in which $i\ne j$ are joined when $(q_i,q_j)\ge2h$.

Let $H$ be the power of $2$ with $h\le H<2h$, and $\cH=\{2,4,8,\dots,H\}$, so that $|\cH|\le2(1+\log h)$. For $r\in\cH$, $r<H$, let $I_r=\{x\in\mathbb R/\Z:\ 1/(2r)<\nn{x}\le1/r\}$, and $I_H=\{x:0<\nn{x}\le1/H\}$. These sets partition $(\mathbb R/\Z)\setminus\{0\}$, and
\begin{equation}\label{eq:shell}
x\in I_r\ \Longrightarrow\ \nn{x}\le1/r\quad\text{and}\quad F(x)\le2r.
\end{equation}
The number of $\br\in\cH^n$ with $\min_ir_i=H/2^j$ is at most $n(j+1)^{n-1}$, hence
\begin{equation}\label{eq:minsum}
\sum_{\br\in\cH^3}\min_ir_i\le36H,\qquad \sum_{\br\in\cH^4}\min_ir_i\le208H.
\end{equation}

\subsection*{The weight \texorpdfstring{$F$}{F}}

\begin{lemma}\label{lem:F}
Let $x,y,\theta\in\mathbb R/\Z$, let $g\ge1$ and $d\ge2$ be integers, and $\beta\in\frac1d\Z/\Z$. Then
\begin{enumerate}
\item[(i)] $F(x)F(y)\le2F(x+y)\big(F(x)+F(y)\big)$;
\item[(ii)] $\sum_{j\bmod g}F(\theta+j/g)\le2h+2g(2+\log h)$;
\item[(iii)] $\sum_{x\in\frac1d\Z/\Z,\,x\ne0}F(x)\le2d(2+\log h)$ and $\sum_{x\in\frac1d\Z/\Z,\,x\ne0}F(x)^2\le6d\min(d,h)$;
\item[(iv)] $\sum_{x\in\frac1d\Z/\Z,\,x\ne0,\,x\ne\beta}F(x)F(\beta-x)\le8d(2+\log h)F(\beta)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Since $\nn{x+y}\le2\max(\nn{x},\nn{y})$, we have
\[
\min(F(x),F(y))=\min\big(h,1/\max(\nn{x},\nn{y})\big)\le2F(x+y),
\]
also when $x+y=0$; and $F(x)F(y)$ is the product of the smaller and the larger of $F(x)$ and $F(y)$.

(ii) First, $\sum_{k=1}^{g}\min(h,g/k)\le g(2+\log h)$: if $g\le h$ the sum is at most $g(1+\log g)$; if $g>h$, the terms with $k\le g/h$ contribute at most $g$, and the others at most $g\sum_{g/h<k\le g}1/k\le g(1+\log h)$. Now the $g$ points $\theta+j/g$ are spaced by $1/g$ on the circle. Among those with a representative in $[0,1/2]$, the $k$-th in increasing order ($k=0,1,\dots$) has $\nn{\cdot}\ge k/g$, so that $F\le h$ for $k=0$ and $F\le\min(h,g/k)$ for $k\ge1$; the same holds for the others. The sum is therefore at most $2h+2g(2+\log h)$.

(iii) The non-zero points are $\pm a/d$ with $1\le a\le d/2$, and $F(a/d)=\min(h,d/a)$. The first sum is at most $2\sum_{a\le d}\min(h,d/a)\le2d(2+\log h)$. The second is at most $2d^2\sum_a a^{-2}\le4d^2$ if $d\le h$, and at most $2\big(\sum_{a\le d/h}h^2+d^2\sum_{a>d/h}a^{-2}\big)\le2(dh+2dh)$ if $d>h$.

(iv) By (i) each term is at most $2F(\beta)(F(x)+F(\beta-x))$, and both $x$ and $\beta-x$ run over non-zero points of $\frac1d\Z/\Z$, each at most once; apply (iii).
\end{proof}

\begin{lemma}\label{lem:peel}
Let $g\ge h$ be an integer and $y_1,y_2\in\mathbb R/\Z$. Then
\[
\sum_{\alpha\in\frac1g\Z/\Z}F(\alpha+y_1)F(-\alpha+y_2)\le8g(3+\log h)\,F(y_1+y_2).
\]
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:F}(i) each term is at most $2F(y_1+y_2)\big(F(\alpha+y_1)+F(-\alpha+y_2)\big)$, and by Lemma~\ref{lem:F}(ii) each of the two sums over $\alpha$ is at most $2h+2g(2+\log h)\le2g(3+\log h)$, because $g\ge h$.
\end{proof}

The hypothesis $g\ge h$ cannot be dropped: for $g=1$ and $y_1=y_2=0$ the left side is $h^2$.

\subsection*{Euler products}

\begin{lemma}\label{lem:euler}
All sums being over divisors of $q$:
\begin{enumerate}
\item[(i)] $\prod_{p\mid q}(1+c/p)\le P^{c}$ for every real $c\ge1$;
\item[(ii)] $\sum_{m\mid q}1/\varphi(m)=P$, $\ \sum_{m\mid q}m/\varphi(m)^2\le P^2$, and $\sum_{w\mid m\mid q}m/\varphi(m)^2\le(w/\varphi(w)^2)P^2\le P^3/\varphi(w)$ for $w\mid q$;
\item[(iii)] $\sum_{w\mid q}c^{\omega(w)}(w/\varphi(w))^{j}/w\le P^{c2^j}$ for real $c\ge1$ and integers $j\ge0$;
\item[(iv)] $\sum_{\bq}\prod_i(q_i/\varphi(q_i))/L(\bq)\le P^{176}$, the sum being over the admissible vectors $\bq$ of length $4$ of divisors of $q$; for length $3$ the sum is at most $P^{32}$;
\item[(v)] $n/\varphi(n)\le(1+\log n)^2$ for every integer $n\ge1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) $(p/(p-1))^{c}\ge1+c/(p-1)\ge1+c/p$. (ii) The sums are $\prod_{p\mid q}(1+1/(p-1))$ and $\prod_{p\mid q}(1+p/(p-1)^2)\le\prod_{p\mid q}(p/(p-1))^2$; for $m=wm'$ the summand is multiplicative, and $w/\varphi(w)\le P$. (iii) The sum is $\prod_{p\mid q}\big(1+c(p/(p-1))^j/p\big)\le\prod_{p\mid q}(1+c2^j/p)$. (iv) An admissible vector of length $k$ is a choice, for each $p\mid q$, of a set $S_p\subseteq\{1,\dots,k\}$ with $|S_p|=0$ or $|S_p|\ge2$, namely $S_p=\{i:p\mid q_i\}$. Hence the sum is $\prod_{p\mid q}\big(1+\frac1p\sum_{|S|\ge2}(p/(p-1))^{|S|}\big)$, the number of sets $S$ is $11$ for $k=4$ and $4$ for $k=3$, and $(p/(p-1))^{|S|}\le2^{k}$; apply (i) with $c=11\cdot16$ and $c=4\cdot8$. (v) $n/\varphi(n)\le\prod_{p\mid n}(1+1/p)^2$ and $\prod_{p\mid n}(1+1/p)\le\sum_{d\le n}1/d$.
\end{proof}

The exponents in (iii) and (iv) are crude. In Theorem~\ref{thm:main} they affect only the powers of $\log h$, since it uses the bounds of Sections~\ref{sec:prelim} to~\ref{sec:proof} only for moduli with $P\ll\log h$ (Section~\ref{sec:R4}).

\begin{lemma}\label{lem:rho}
For $t\in\G$, $t\ne0$, with $w=\den(t)$, let
\[
\rho(t)=\sum_{u_1,u_2\mid q}\frac{1}{\varphi(u_1)\varphi(u_2)}\,\#\big\{(y_1,y_2)\in\cF(u_1)\times\cF(u_2):\ y_1+y_2=t\big\}.
\]
Then $\rho(t)\le P\cdot3^{\omega(w)}/\varphi(w)$.
\end{lemma}

\begin{proof}
The condition and the weight factorise over the primes, so $\rho(t)=\prod_{p\mid q}\rho_p$, where $\rho_p$ is the sum, over the pairs in $\G_p^2$ with sum $t_p$, of $(p-1)^{-m}$, $m$ being the number of non-zero entries. If $p\nmid w$ the pairs are $(0,0)$ and $(s,-s)$ with $s\ne0$, and $\rho_p=1+(p-1)^{-1}$. If $p\mid w$ they are $(t_p,0)$, $(0,t_p)$ and $(s,t_p-s)$ with $s\notin\{0,t_p\}$, and $\rho_p=2/(p-1)+(p-2)/(p-1)^2\le3/(p-1)$.
\end{proof}

\section{Lattice points}\label{sec:lattice}

The following lemma is standard; we include its short proof, a covering argument, for completeness.

\begin{lemma}\label{lem:lattice}
Let $V$ be a real vector space of dimension $n\ge1$ with a Haar measure $\vol$, let $\Lambda\subset V$ be a lattice of rank $n$ and covolume $\det\Lambda$, and $K\subset V$ a compact convex set, symmetric about the origin. If $K$ contains $n$ linearly independent vectors of $\Lambda$, then
\[
\#(\Lambda\cap K)\le(n+1)^n\,\frac{\vol(K)}{\det\Lambda}.
\]
\end{lemma}

\begin{proof}
Let $v_1,\dots,v_n\in\Lambda\cap K$ be independent, $\Lambda'=\bigoplus\Z v_i$, $m=[\Lambda:\Lambda']$ and $\Pi=\{\sum t_iv_i:0\le t_i<1\}$, so that $\vol(\Pi)=m\det\Lambda$. Each point of $\Pi$ is $n$ times a convex combination of the points $t_iv_i\in K$, so $\Pi\subset nK$. The translates of $\Pi$ by $\Lambda'$ tile $V$, and $\Lambda$ is a union of $m$ cosets of $\Lambda'$; hence every point of $V$ lies in exactly $m$ of the sets $\lambda+\Pi$, $\lambda\in\Lambda$. For $\lambda\in\Lambda\cap K$ we have $\lambda+\Pi\subset(n+1)K$. Integrating the inequality $\sum_{\lambda\in\Lambda\cap K}1_{\lambda+\Pi}\le m\,1_{(n+1)K}$ gives $\#(\Lambda\cap K)\,m\det\Lambda\le m(n+1)^n\vol(K)$.
\end{proof}

\begin{corollary}\label{cor:box}
Let $k\ge2$, let $q_1,\dots,q_k\ge1$ be integers with least common multiple $L$, and $n_1,\dots,n_k>0$ real numbers. Suppose that there is a tree $T$ on the set $\{1,\dots,k\}$ such that for every edge $\{i,j\}$ of $T$
\begin{equation}\label{eq:edge}
(q_i,q_j)\ge\max\big(q_i/n_i,\ q_j/n_j\big).
\end{equation}
Then for every real $c$
\[
\#\Big\{a\in\Z^k:\ |a_i|\le n_i\ (1\le i\le k),\ \sum_{i=1}^{k}\frac{a_i}{q_i}=c\Big\}\le(4k)^{k-1}\,\prod_{i=1}^{k}n_i\cdot\min_{1\le j\le k}\frac{q_j}{n_jL}.
\]
\end{corollary}

\begin{proof}
Let $d_i=L/q_i$, so that $(d_1,\dots,d_k)=1$, let $V=\{a\in\mathbb R^k:\sum a_id_i=0\}$, $\Lambda=\Z^k\cap V$ and $K=\prod[-n_i,n_i]$. If the set in question is not empty and $a_0$ is one of its elements, then $a\mapsto a-a_0$ maps it injectively into $\Lambda\cap2K$. For an edge $\{i,j\}$ of $T$ and $\gamma=(q_i,q_j)$, the vector $e_{ij}$ with $i$-th coordinate $q_i/\gamma$, $j$-th coordinate $-q_j/\gamma$ and the others zero lies in $\Lambda$, and in $K$ by \eqref{eq:edge}. The $k-1$ vectors $e_{ij}$, $\{i,j\}\in T$, are independent: in a vanishing linear combination the coefficient of the edge at a leaf of $T$ is zero, and one removes the leaf and repeats. Fix $j$. The projection $\pi_j$ which forgets the $j$-th coordinate is an isomorphism of $V$ onto $\mathbb R^{k-1}$; the image of $2K\cap V$ lies in $\prod_{i\ne j}[-2n_i,2n_i]$, and $\pi_j(\Lambda)=\{b\in\Z^{k-1}:\sum_{i\ne j}b_id_i\equiv0\ (\mathrm{mod}\ d_j)\}$ has index exactly $d_j$ in $\Z^{k-1}$, because $(\gcd_{i\ne j}d_i,d_j)=1$. Lemma~\ref{lem:lattice}, applied in $\mathbb R^{k-1}$ to the lattice $\pi_j(\Lambda)$ and the body $\pi_j(2K\cap V)$, which contains the independent vectors $\pi_j(e_{il})$, gives $\#(\Lambda\cap2K)\le k^{k-1}4^{k-1}\prod_{i\ne j}n_i/d_j$.
\end{proof}

No condition of reducedness is imposed on the $a_i$ in Corollary~\ref{cor:box}, and the $q_i$ need not be squarefree. Condition \eqref{eq:edge} cannot be omitted: for $\bq=(2g,3g,2g',3g')$ with distinct large primes $g,g'$ and $n_i=q_i/r$, the lattice contains the multiples of $(2,-3,0,0)$ and of $(0,0,2,-3)$, and for $12<r\le\min(g,g')$ the number of points is of order $r$ times the bound.

\section{Three fractions with small denominators}\label{sec:three}

For numerators and denominators in balanced boxes, $|a_i|\le n$ and $q_i\le Q$, the bound $\ll(\log Q)^{O(1)}n^2Q$ for three fractions is due to Blomer and Br\"udern \cite[Lemma~3]{BB}, under slightly different coprimality conditions, as recorded in \cite[Section~1.3]{BK}, and the case of three fractions of \cite[Theorem~4]{BK} concerns fractions in intervals of arbitrary lengths. Lemma~\ref{lem:three} is that case for squarefree denominators, with explicit constants; its proof follows \cite[Section~2.2]{BK}.

\begin{lemma}\label{lem:three}
Let $Q_1,Q_2,Q_3\ge1$ be real numbers and $A_1,A_2,A_3\subseteq[-1,1]$ intervals of lengths $\delta_i\ge1/Q_i$. The number $N$ of triples of pairs $(a_i,q_i)$, $i=1,2,3$, of integers with
\[
q_i\ \text{squarefree},\quad1\le q_i\le Q_i,\quad(a_i,q_i)=1,\quad a_i/q_i\in A_i,\qquad\frac{a_1}{q_1}+\frac{a_2}{q_2}+\frac{a_3}{q_3}\in\Z,
\]
satisfies
\[
N\le280\,\big(1+\log_2\max_iQ_i\big)^4\,\max(\delta_1\delta_2,\delta_2\delta_3)\,Q_1Q_2Q_3.
\]
\end{lemma}

\begin{proof}
We may assume that the $A_i$ are closed. Let $n=\sum a_i/q_i$; it is an integer with $|n|\le3$. A prime dividing one of the $q_i$ divides at least two of them, since the fractions are reduced. As the $q_i$ are squarefree, let $g$ be the product of the primes dividing all three, and $g_{12}$, $g_{13}$, $g_{23}$ the products of the primes dividing exactly the two $q_i$ indicated. Then $g,g_{12},g_{13},g_{23}$ are pairwise coprime,
\begin{equation}\label{eq:three1}
q_1=gg_{12}g_{13},\quad q_2=gg_{12}g_{23},\quad q_3=gg_{13}g_{23},\qquad a_1g_{23}+a_2g_{13}+a_3g_{12}=n\,gg_{12}g_{13}g_{23}.
\end{equation}
Each of the four numbers lies in exactly one interval $[G,2G)$ with $G$ a power of $2$, $1\le G\le\max Q_i$; the quadruple $(G,G_{12},G_{13},G_{23})$ of these powers is the \emph{class} of the triple. There are at most $(1+\log_2\max Q_i)^4$ classes, an interval $[G,2G)$ contains $G$ integers, and in a class
\begin{equation}\label{eq:three2}
GG_{12}G_{13}\le Q_1,\qquad GG_{12}G_{23}\le Q_2,\qquad GG_{13}G_{23}\le Q_3.
\end{equation}
Consider a class with $G_{12}\le G_{23}$ and a fixed $n$. A triple of the class is determined by the following successive choices. First $(g,g_{12},g_{13})$: at most $GG_{12}G_{13}$ choices; this fixes $q_1$. Next, $A_1$ is covered by at most $2\delta_1Q_1$ closed intervals of length $1/Q_1$, since $\delta_1Q_1\ge1$; choose one that contains $a_1/q_1$; then $a_1$ lies in an interval of length $q_1/Q_1\le1$ and has at most $2$ values. In the same way choose a closed interval $J$ of length $1/Q_2$ that contains $a_2/q_2$: at most $2\delta_2Q_2$ choices. Now reduce the last equation of \eqref{eq:three1} modulo $g_{12}$: $a_2g_{13}\equiv-a_1g_{23}$, so $a_2\equiv b\,g_{23}\pmod{g_{12}}$, where $b$ is the integer in $[0,g_{12})$ with $b\,g_{13}\equiv-a_1\pmod{g_{12}}$; it is known, since $(g_{13},g_{12})=1$. Write $a_2=b\,g_{23}+kg_{12}$ with $k\in\Z$. Then
\[
\frac{a_2}{q_2}=\frac{b}{gg_{12}}+\frac{k}{gg_{23}},\qquad\text{that is,}\qquad\frac{k}{g_{23}}\in gJ-\frac{b}{g_{12}},
\]
a known interval of length $g/Q_2$. If some triple of the class has the data chosen so far, then for it $g/Q_2\le g/q_2=1/(g_{12}g_{23})\le1/(G_{12}G_{23})$. The fraction $k/g_{23}$ is in lowest terms, because a common prime factor of $k$ and $g_{23}$ would divide $a_2$ and $q_2$; its denominator is less than $2G_{23}$, and two distinct fractions in lowest terms with denominators less than $2G_{23}$ differ by more than $1/(4G_{23}^2)$. Hence $k/g_{23}$ takes at most $1+4G_{23}/G_{12}\le5G_{23}/G_{12}$ values. Its value determines $g_{23}$ and $k$, hence $q_2$, $a_2$, $q_3$, and then $a_3$ by \eqref{eq:three1}. Multiplying the numbers of choices and using \eqref{eq:three2}, the class contains at most
\[
GG_{12}G_{13}\cdot2\delta_1Q_1\cdot2\cdot2\delta_2Q_2\cdot5\,G_{23}/G_{12}=40\,\delta_1\delta_2Q_1Q_2\cdot GG_{13}G_{23}\le40\,\delta_1\delta_2Q_1Q_2Q_3
\]
triples with the given $n$. For a class with $G_{12}>G_{23}$ the same argument with the indices $1$ and $3$ exchanged gives at most $40\,\delta_3\delta_2Q_1Q_2Q_3$. Summing over the classes and the seven values of $n$ gives the lemma.
\end{proof}

For $Y\ge2$ let $U_3^\flat(Y)$ be the sum of $\prod_i\varphi(q_i)^{-1}F(a_i/q_i)$ over all triples of reduced fractions $a_i/q_i\in\mathbb Q/\Z$ with squarefree denominators $1<q_i\le Y$ and $\sum_ia_i/q_i\in\Z$.

\begin{lemma}\label{lem:U3flat}
For $Y\ge2$ we have $U_3^\flat(Y)\ll h\,(\log2Y)^{16}$.
\end{lemma}

\begin{proof}
Represent the fractions by integers $a_i\in(-q_i/2,q_i/2]$, $a_i\ne0$; then $F(a_i/q_i)/q_i=\min(h/q_i,1/|a_i|)$. Sort the triples into blocks $Q_i/2<q_i\le Q_i$, $M_i/2<|a_i|\le M_i$, with $Q_i$ and $M_i$ powers of $2$, $2\le Q_i<2Y$, $1\le M_i<Q_i$; there are at most $(1+\log_22Y)^6$ blocks. In a block, $F(a_i/q_i)/q_i\le2/\max(M_i,Q_i/h)$, and $\prod_iq_i/\varphi(q_i)\le(1+\log Y)^6$ by Lemma~\ref{lem:euler}(v); moreover $a_i/q_i$ lies in the interval $[-2M_i/Q_i,2M_i/Q_i]\cap[-\frac12,\frac12]$, of length $\delta_i=\min(4M_i/Q_i,1)\ge1/Q_i$. Since $\delta_i\delta_jQ_iQ_jQ_l\le16M_iM_jQ_l$, Lemma~\ref{lem:three} shows that the number of triples in the block is at most $280(1+\log_22Y)^4\cdot16\,\max(M_1M_2Q_3,\,M_2M_3Q_1)$. Now for every labelling $\{i,j,l\}=\{1,2,3\}$
\[
\frac{M_iM_jQ_l}{\prod_{m=1}^{3}\max(M_m,Q_m/h)}\le1\cdot1\cdot h.
\]
Hence a block contributes $\ll(1+\log Y)^6(1+\log_22Y)^4h$, and the lemma follows on summing over the blocks.
\end{proof}

\section{Four fractions with small denominators}\label{sec:four}

Cayley's cubic surface is defined by $x_2x_3x_4+x_1x_3x_4+x_1x_2x_4+x_1x_2x_3=0$. It contains nine lines: the six lines $x_i=x_j=0$ and the three lines $x_i+x_j=x_k+x_l=0$. Let $U$ be the complement of these lines in the surface, and
\begin{align*}
N(B)&=\#\{x\in\Z^4:\ x\in U,\ x\ \text{primitive},\ \max|x_i|\le B\},\\
N^*(B)&=\#\{x\in\Z^4:\ x\in U,\ \max|x_i|\le B\}.
\end{align*}
Heath-Brown \cite{HB} proved that $B(\log B)^6\ll N(B)\ll B(\log B)^6$. We use the upper bound only, in the form $N(B)\ll B(\log2B)^6$ for $B\ge1$ (for bounded $B$ this is trivial, after enlarging the constant). In fact the weaker bound $N(B)\ll_\epsilon B^{1+\epsilon}$ suffices, since the divisor bound loses a factor $B^\epsilon$ in the proof below anyway; Heath-Brown remarks that a bound of this order would have been somewhat easier to establish \cite[Introduction]{HB}. Since $N^*(B)=\sum_{d\le B}N(B/d)$, the upper bound gives
\begin{equation}\label{eq:HB}
N^*(B)\ll B(\log2B)^7\qquad(B\ge1).
\end{equation}

We now prove Theorem~\ref{thm:fractions}, which is used in Section~\ref{sec:distinct}. The substitution below occurs, with one numerator different from $1$, in \cite{ET}, and, for two and three terms, in \cite[proof of Lemma~3.7]{AKOS}.

\begin{proof}[Proof of Theorem~\ref{thm:fractions}]
Let $(a,q)$ be one of the vectors counted, and put $X_i=q_i\prod_{j\ne i}a_j$. Then $X_i$ is a non-zero integer, $|X_i|\le B$, and $\sum_i1/X_i=(\prod_ja_j)^{-1}\sum_ia_i/q_i=0$, so $X$ lies on the surface and on none of the lines $x_i=x_j=0$. If $X_i+X_j=0$ then $1/X_i+1/X_j=0$, that is, $a_i/q_i+a_j/q_j=0$, which is excluded. Hence $X\in U$, and by \eqref{eq:HB} the number of possible $X$ is $\ll B(\log2B)^7$. Given $X$, each $a_i$ divides $X_j$ for $j\ne i$, a non-zero integer of absolute value at most $B$; so there are $\ll_\epsilon B^{\epsilon}$ possibilities for each $a_i$, and then $q_i=X_i/\prod_{j\ne i}a_j$ is determined. The number in question is therefore $\ll_\epsilon B^{1+5\epsilon}$, and $\epsilon$ is arbitrary.
\end{proof}

\section{Three fractions and an arbitrary modulus}\label{sec:U3}

Let
\[
U_3(q)=\sum_{\substack{\bq=(q_1,q_2,q_3)\\1<q_i\mid q}}\lambda(\bq)S(\bq)=\sum_{x\ \text{of length}\ 3}\ \prod_{i=1}^{3}\nu(x_i)F(x_i).
\]
By \eqref{eq:Vsol}, $|V_3(q;h)|\le U_3(q)$.

\begin{proposition}\label{prop:U3}
$U_3(q)\ll h\,(1+\log h)^{16}P^{32}$.
\end{proposition}

\begin{proof}
Only admissible $\bq$ contribute. For $\br\in\cH^3$ let $\mathcal N(\bq;\br)$ be the number of $x\in\Sol(\bq)$ with $\nn{x_i}\le1/r_i$ for all $i$; by \eqref{eq:shell}, $S(\bq)\le8\sum_{\br}r_1r_2r_3\,\mathcal N(\bq;\br)$. Writing $x_i=a_i/q_i$ with $a_i\in(-q_i/2,q_i/2]$, the conditions become $|a_i|\le n_i:=q_i/r_i$ and $\sum a_i/q_i\in\{-1,0,1\}$.

\emph{Case~I: $\Gamma(\bq)$ is connected.} Let $T$ be a spanning tree of $\Gamma(\bq)$. For an edge $\{i,j\}$ we have $(q_i,q_j)\ge2h>H\ge\max(r_i,r_j)=\max(q_i/n_i,q_j/n_j)$, which is \eqref{eq:edge}. By Corollary~\ref{cor:box}, with $q_j/(n_jL)=r_j/L$,
\[
\mathcal N(\bq;\br)\le3\cdot144\,\frac{\prod_iq_i}{\prod_ir_i}\cdot\frac{\min_jr_j}{L(\bq)},\qquad S(\bq)\ll\frac{\prod_iq_i}{L(\bq)}\sum_{\br\in\cH^3}\min_jr_j\ll h\,\frac{\prod_iq_i}{L(\bq)}
\]
by \eqref{eq:minsum}. By Lemma~\ref{lem:euler}(iv) these $\bq$ contribute $\ll hP^{32}$ to $U_3(q)$.

\emph{Case~II: $\Gamma(\bq)$ is not connected.} Then some vertex is isolated; by symmetry, at the cost of a factor $3$, let it be $1$, so that $\gamma_2:=(q_1,q_2)<2h$ and $\gamma_3:=(q_1,q_3)<2h$. Let $g$ be the product of the primes dividing $q_2q_3$ but not $q_1$. By admissibility these primes divide both $q_2$ and $q_3$, and every prime of $q_1$ divides $q_2$ or $q_3$; hence $q_2=g\gamma_2$, $q_3=g\gamma_3$ and $q_1\mid\gamma_2\gamma_3$, $q_1<4h^2$. By Lemma~\ref{lem:dec}, $x_2=\alpha+y_2$ and $x_3=-\alpha+y_3$ with $\alpha\in\cF(g)$, $y_i\in\cF(\gamma_i)$, $x_1+y_2+y_3=0$, and $\lambda(\bq)=\varphi(g)^{-2}\nu(x_1)\nu(y_2)\nu(y_3)$.

If $g\ge h$, Lemma~\ref{lem:peel} gives $\sum_{\alpha}F(\alpha+y_2)F(-\alpha+y_3)\le8g(3+\log h)F(x_1)$ for fixed $(x_1,y_2,y_3)$. The sum of $\nu(y_2)\nu(y_3)$ over the $(\gamma_2,\gamma_3,y_2,y_3)$ with $y_2+y_3=-x_1$ is at most $\rho(-x_1)$. By Lemmas~\ref{lem:rho}, \ref{lem:F}(iii) and~\ref{lem:euler}(ii),(iii), these $\bq$ contribute at most
\begin{multline*}
\sum_{g\mid q}\frac{8g(3+\log h)}{\varphi(g)^2}\sum_{x_1\ne0}\nu(x_1)F(x_1)^2\rho(-x_1)\\
\le8(3+\log h)P^3\sum_{1<q_1\mid q}\frac{3^{\omega(q_1)}}{\varphi(q_1)^2}\,6q_1h\le48(3+\log h)\,h\,P^{15}.
\end{multline*}
If $g<h$, then $q_1,q_2,q_3<4h^2$, and these $\bq$ contribute at most $U_3^\flat(4h^2)\ll h(1+\log h)^{16}$ by Lemma~\ref{lem:U3flat}.
\end{proof}

\section{Four fractions with distinct denominators}\label{sec:distinct}

Let $D$ be the set of the vectors $\bq=(q_1,\dots,q_4)$ of pairwise distinct divisors $q_i>1$ of $q$, and $T_D(q)=\sum_{\bq\in D}\lambda(\bq)S(\bq)$, which is \eqref{eq:TD}. For $\bq\in D$ and $x\in\Sol(\bq)$ we have $x_i+x_j\ne0$ for $i\ne j$, since $x_i=-x_j$ would give $q_i=q_j$.

\begin{proposition}\label{prop:D}
For every $\epsilon>0$, $\ T_D(q)\ll_\epsilon h^{1+\epsilon}P^{176}$.
\end{proposition}

\begin{proof}
Only admissible $\bq$ contribute. As in the proof of Proposition~\ref{prop:U3}, for $\br\in\cH^4$ let $\mathcal N(\bq;\br)$ be the number of $x\in\Sol(\bq)$ with $\nn{x_i}\le1/r_i$; then
\begin{equation}\label{eq:Sq}
S(\bq)\le16\sum_{\br\in\cH^4}r_1r_2r_3r_4\,\mathcal N(\bq;\br),
\end{equation}
and $x$ corresponds to $a\in\Z^4$ with $a_i\in(-q_i/2,q_i/2]$, $0<|a_i|\le n_i:=q_i/r_i$ and $\sum a_i/q_i\in\Z\cap[-2,2]$. Each $\bq\in D$ is in exactly one of two cases: (I) $\Gamma(\bq)$ has a connected component with at least three vertices; (II) every component has at most two vertices.

\emph{Case~I, $\Gamma(\bq)$ connected.} With a spanning tree, Corollary~\ref{cor:box} applies as in Case~I of Proposition~\ref{prop:U3}, for each of the at most five values of $\sum a_i/q_i$:
\[
\mathcal N(\bq;\br)\le5\cdot4096\,\frac{\prod_iq_i}{\prod_ir_i}\cdot\frac{\min_jr_j}{L(\bq)},\qquad S(\bq)\ll h\,\frac{\prod_iq_i}{L(\bq)}
\]
by \eqref{eq:Sq} and \eqref{eq:minsum}.

\emph{Case~I, a component with exactly three vertices,} say $\{2,3,4\}$. Since $\bq$ is admissible, every prime of $q_1$ divides another $q_j$, so $\lcm(q_2,q_3,q_4)=L(\bq)$. Fix $\br$. There are at most $2n_1=2q_1/r_1$ non-zero integers $a_1$ with $|a_1|\le n_1$. For each of them $(a_2,a_3,a_4)$ lies in $\prod_{i\ge2}[-n_i,n_i]$, and $\sum_{i\ge2}a_i/q_i=m-a_1/q_1$ for an integer $m$, which has at most four values because the left side is in $[-\frac32,\frac32]$. The graph induced on $\{2,3,4\}$ is connected, and Corollary~\ref{cor:box} for the vector $(q_2,q_3,q_4)$ gives at most $144\,n_2n_3n_4\min_{j\ge2}r_j/L(\bq)$ triples for each value. Hence
\[
\mathcal N(\bq;\br)\le2\cdot4\cdot144\,\frac{\prod_iq_i}{\prod_ir_i}\cdot\frac{\min_{j\ge2}r_j}{L(\bq)},\qquad S(\bq)\ll\frac{\prod_iq_i}{L(\bq)}\,|\cH|\sum_{(r_2,r_3,r_4)}\min_{j\ge2}r_j\ll h(1+\log h)\frac{\prod_iq_i}{L(\bq)}.
\]
Here it is essential that $a_1\ne0$: when $n_1<1$ there is no such $a_1$, whereas the value $a_1=0$ would carry the weight $F(0)=h$.

In both sub-cases $S(\bq)\ll h(1+\log h)\prod_iq_i/L(\bq)$, and by Lemma~\ref{lem:euler}(iv) the vectors of Case~I contribute
\begin{equation}\label{eq:TI}
T_{\mathrm I}\ll h(1+\log h)\sum_{\bq\ \text{admissible}}\frac{\prod_iq_i/\varphi(q_i)}{L(\bq)}\le h(1+\log h)\,P^{176}.
\end{equation}

\emph{Case~II.} There is a partition of the indices into two pairs with no edge of $\Gamma(\bq)$ between the pairs (the components, if there are two of them with two vertices; the component with two vertices and the two isolated vertices; any partition if all vertices are isolated). Choose one such partition for each $\bq$ of Case~II. Consider the $\bq$ for which it is $\{1,2\},\{3,4\}$; thus $(q_i,q_j)<2h$ for $i\in\{1,2\}$, $j\in\{3,4\}$. Let $g$ be the product of the primes dividing $q_1q_2$ but not $q_3q_4$, and $g'$ the product of the primes dividing $q_3q_4$ but not $q_1q_2$. By admissibility $q_1=gu_1$, $q_2=gu_2$, where $u_i$ is the product of the primes of $q_i$ that divide $q_3q_4$; as $u_i$ divides $(q_i,q_3)(q_i,q_4)$, we have $u_i<4h^2$. Similarly $q_3=g'u_3$, $q_4=g'u_4$ with $u_3,u_4<4h^2$. The numbers $g$, $g'$, $u_1u_2u_3u_4$ are pairwise coprime, and $u_1\ne u_2$, $u_3\ne u_4$ because $\bq\in D$. By Lemma~\ref{lem:dec}, applied twice, every $x\in\Sol(\bq)$ is
\[
x_1=\alpha+y_1,\quad x_2=-\alpha+y_2,\quad x_3=\alpha'+y_3,\quad x_4=-\alpha'+y_4,
\]
with $\alpha\in\cF(g)$, $\alpha'\in\cF(g')$, $y_i\in\cF(u_i)$, $\sum_iy_i=0$; $x$ is determined by $(\alpha,\alpha',y)$, and $\lambda(\bq)=\varphi(g)^{-2}\varphi(g')^{-2}\prod_i\nu(y_i)$. Put $t=y_1+y_2=x_1+x_2=-(y_3+y_4)$; then $t\ne0$. We distinguish three sub-cases and denote by $T_{\mathrm a}$, $T_{\mathrm b}$ the sums of $\lambda(\bq)S(\bq)$ over the $\bq\in D$ with no edge between $\{1,2\}$ and $\{3,4\}$ and with, respectively, $g,g'\ge h$, and $g'\ge h>g$.

\emph{(a) $g\ge h$ and $g'\ge h$.} For fixed $y$, Lemma~\ref{lem:peel} applied twice gives $\sum_{\alpha,\alpha'}\prod_iF(x_i)\le64gg'(3+\log h)^2F(t)^2$. Summing over $g$ and $g'$ by Lemma~\ref{lem:euler}(ii), over the $(u_1,u_2,y_1,y_2)$ with $y_1+y_2=t$ and the $(u_3,u_4,y_3,y_4)$ with $y_3+y_4=-t$ by Lemma~\ref{lem:rho}, and over $t$ with $\den t=w$ by Lemma~\ref{lem:F}(iii) and Lemma~\ref{lem:euler}(iii),
\begin{equation}\label{eq:Ta}
\begin{aligned}
T_{\mathrm a}&\le64(3+\log h)^2P^4\sum_{t\ne0}F(t)^2\rho(t)\rho(-t)\\
&\le384(3+\log h)^2P^6\,h\sum_{w\mid q}\frac{9^{\omega(w)}}{w}\Big(\frac{w}{\varphi(w)}\Big)^2\le384(3+\log h)^2\,h\,P^{42}.
\end{aligned}
\end{equation}

\emph{(b) $g'\ge h>g$.} Then $q_1,q_2<4h^3$, and $w:=\den(x_1+x_2)=\den(t)$ divides $\lcm(u_1,u_2)$, so $1<w<16h^4$. For fixed $(x_1,x_2,y_3,y_4)$, Lemma~\ref{lem:peel} gives $\sum_{\alpha'}F(x_3)F(x_4)\le8g'(3+\log h)F(x_1+x_2)$. Summing over $g'$ and over the $(u_3,u_4,y_3,y_4)$ with $y_3+y_4=-(x_1+x_2)$ as before,
\[
T_{\mathrm b}\le8(3+\log h)P^3\sum_{\substack{x_1,x_2\in\G\setminus\{0\},\ x_1+x_2\ne0\\ \den x_1,\ \den x_2<4h^3,\ w<16h^4}}3^{\omega(w)}\,\frac{\nu(x_1)\nu(x_2)}{\varphi(w)}\,F(x_1)F(x_2)F(x_1+x_2).
\]
The triples $(x_1,x_2,-(x_1+x_2))$ are solutions of length $3$ with denominators less than $16h^4$, each occurring once and with the weight it has in $U_3^\flat(16h^4)$. Since $3^{\omega(w)}\le\tau(w)^2\ll_\epsilon h^{\epsilon}$, Lemma~\ref{lem:U3flat} gives
\begin{equation}\label{eq:Tb}
T_{\mathrm b}\ll_\epsilon(3+\log h)P^3\,h^{\epsilon}\,h\,(\log32h^4)^{16}\ll_\epsilon h^{1+2\epsilon}P^3.
\end{equation}

\emph{(c) $g<h$ and $g'<h$.} Then $q_i<4h^3$ for all $i$. We bound the sum $T_{\mathrm c}$ of $\lambda(\bq)S(\bq)$ over all $\bq\in D$ with $\max q_i<4h^3$; all terms are non-negative. For $x\in\Sol(\bq)$ write $x_i=a_i/q_i$ with $a_i\in(-q_i/2,q_i/2]$, so that $|a_i|=q_i\nn{x_i}$. The integer $s=\sum a_i/q_i$ has $|s|\le2$, and $|s|=2$ would force all $q_i=2$; so $s\in\{-1,0,1\}$. If $s=\pm1$, some $j$ has $sa_j/q_j\ge\frac14$; replace $a_j$ by $a_j-sq_j$, whose absolute value is $q_j-|a_j|\le3|a_j|$. We obtain integers $a_i'$ with
\[
\sum_i\frac{a_i'}{q_i}=0,\qquad0<|a_i'|\le3q_i\nn{x_i},\qquad\frac{a_i'}{q_i}\equiv x_i\pmod1,
\]
and $a_i'/q_i+a_j'/q_j\ne0$ for $i\ne j$, because $x_i+x_j\ne0$; and $x$ is determined by $(a',\bq)$. Sort into blocks $Q_i/2<q_i\le Q_i$, with $Q_i<8h^3$ a power of $2$, and $x_i\in I_{r_i}$, $\br\in\cH^4$. In a block $|a_i'|\le n_i:=3Q_i/r_i$; the block is empty if some $n_i<1$, and otherwise Theorem~\ref{thm:fractions} bounds the number of its solutions by $\ll_\epsilon B^{1+\epsilon}$, where
\[
B=\max_iQ_i\prod_{j\ne i}n_j=27\,\frac{\prod_jQ_j}{\prod_jr_j}\,\max_ir_i\le27\,(8h^3)^4.
\]
By \eqref{eq:shell} and Lemma~\ref{lem:euler}(v) the weight $\lambda(\bq)\prod_iF(x_i)$ of each solution is at most $256\,(1+\log4h^3)^8\prod_i(r_i/Q_i)$. Hence a block contributes $\ll_\epsilon(1+\log h)^8\max_ir_i\,B^{\epsilon}\ll_\epsilon(1+\log h)^8\,h^{1+12\epsilon}$, and the number of blocks is $\ll(1+\log h)^8$. Therefore
\begin{equation}\label{eq:Tc}
T_{\mathrm c}\ll_\epsilon h^{1+13\epsilon}.
\end{equation}

\emph{Conclusion.} Let $\bq$ be a vector of Case~II. For its chosen partition it falls in exactly one of the sub-cases (a), (b) with $g'\ge h>g$, (b) with $g\ge h>g'$, and (c). Since $\lambda(\bq)S(\bq)$ is invariant under permutations of the indices, the vectors of the first three kinds contribute at most $T_{\mathrm a}+2T_{\mathrm b}$ for each of the three partitions, and those of sub-case (c) are all counted in $T_{\mathrm c}$. Hence $T_D\le T_{\mathrm I}+3(T_{\mathrm a}+2T_{\mathrm b})+T_{\mathrm c}$, and the proposition follows from \eqref{eq:TI}, \eqref{eq:Ta}, \eqref{eq:Tb} and \eqref{eq:Tc}, since $\epsilon$ is arbitrary.
\end{proof}

\section{Coincident denominators and a first bound}\label{sec:proof}

The \emph{pattern} of a solution of length $4$ is the partition of the indices into the classes of equal denominators. There are five types: all denominators distinct; exactly two equal (type $211$, six patterns); equal in two pairs (type $22$, three patterns); three equal (type $31$, four patterns); all equal (type $4$).

\begin{lemma}\label{lem:coinc}
The sum of $\prod_i\nu(x_i)F(x_i)$ over the solutions of length $4$ of types $4$, $31$ and $211$ is at most
\[
6\big(36\,h\,P^{16}+8(2+\log h)P^3\,U_3(q)\big)\ll h(1+\log h)^{17}P^{35}.
\]
\end{lemma}

\begin{proof}
Let $\mathcal C$ be the set of solutions with $\den x_1=\den x_2$ and with either $\den x_3\ne\den x_4$ or $\den x_3=\den x_4=\den x_1$. Every solution of type $4$, $31$ or $211$ lies in $\mathcal C$ after a permutation of the indices that puts two equal denominators in the first two places; so the sum is at most six times the sum over $\mathcal C$. Let $x\in\mathcal C$, $d=\den x_1=\den x_2$ and $b=x_1+x_2=-(x_3+x_4)$.

If $b=0$, then $x_4=-x_3$, so $\den x_3=\den x_4=d$, and $x_2=-x_1$. By Lemma~\ref{lem:F}(iii) and Lemma~\ref{lem:euler}(iii) these solutions contribute
\begin{equation}\label{eq:diag}
\sum_{1<d\mid q}\varphi(d)^{-4}\Big(\sum_{x\in\cF(d)}F(x)^2\Big)^2\le36\sum_{d\mid q}\Big(\frac{d}{\varphi(d)}\Big)^4\frac{\min(d,h)^2}{d^2}\le36\,h\,P^{16}.
\end{equation}

If $b\ne0$, then $(b,x_3,x_4)$ is a solution of length $3$, and $\den b$ divides $d$. For a fixed such triple and a fixed $d$, Lemma~\ref{lem:F}(iv) gives $\sum_{x_1+x_2=b}F(x_1)F(x_2)\le8d(2+\log h)F(b)$, the sum being over $x_1,x_2\in\cF(d)$. The weight is $\varphi(d)^{-2}\nu(x_3)\nu(x_4)$, and $\sum_{\den b\mid d\mid q}d/\varphi(d)^2\le P^3\nu(b)$ by Lemma~\ref{lem:euler}(ii). Dropping the conditions that relate $d$ to $\den x_3$ and $\den x_4$, these solutions contribute at most $8(2+\log h)P^3U_3(q)$. The last assertion follows from Proposition~\ref{prop:U3}.
\end{proof}

\begin{lemma}\label{lem:22}
Let $\Sigma_{22}$ be the part of the sum \eqref{eq:Vsol} for $V_4(q;h)$ over the solutions of type $22$. Then
\[
\big|\Sigma_{22}-3V_2(q;h)^2\big|\le108\,h\,P^{16}+1152\,(2+\log h)^2\,h\,P^{20}.
\]
\end{lemma}

\begin{proof}
The three patterns contribute equally; consider $\den x_1=\den x_3=d$, $\den x_2=\den x_4=d'$, $d\ne d'$. Here $\prod\mu(\den x_i)=1$. Let $b=x_1+x_3=-(x_2+x_4)$. For $k=2$, \eqref{eq:Vsol} reads $V_2=\sum_{1<d\mid q}v(d)$ with $v(d)=\varphi(d)^{-2}\sum_{x\in\cF(d)}|E(x)|^2$. The solutions with $b=0$ have $x_3=-x_1$, $x_4=-x_2$, and contribute $\sum_{d\ne d'}v(d)v(d')=V_2^2-\sum_dv(d)^2$, where $0\le\sum_dv(d)^2\le36hP^{16}$ by \eqref{eq:diag}. For the solutions with $b\ne0$, $\den b$ divides $(d,d')$, and by Lemma~\ref{lem:F}(iv), applied twice, and Lemma~\ref{lem:euler}(ii),(iii), the absolute value of their contribution is at most
\[
\sum_{b\ne0}F(b)^2\Big(\sum_{\den b\mid d\mid q}\frac{8d(2+\log h)}{\varphi(d)^2}\Big)^2\le64(2+\log h)^2P^4\sum_{1<w\mid q}\frac{w^2}{\varphi(w)^4}\,6wh\le384(2+\log h)^2\,h\,P^{20}.\qedhere
\]
\end{proof}

In \cite{MS04} the corresponding terms are treated for every even $k$ by means of \cite[Lemma~2]{MS04}; the direct argument above suffices for $k=4$.

\begin{proposition}\label{prop:old}
For every $\epsilon>0$ there is a constant $C(\epsilon)$ such that for all integers $q>1$ and $h\ge2$
\[
\big|V_4(q;h)-3V_2(q;h)^2\big|\le C(\epsilon)\,h^{1+\epsilon}P^{176}.
\]
\end{proposition}

The exponent $176$ is immaterial: in the proof of Theorem~\ref{thm:main} (Section~\ref{sec:R4}) the proposition is applied only to moduli with $P\ll\log h$.

\begin{proof}
As in Section~\ref{sec:intro}, it suffices to consider squarefree $q$. Split the sum \eqref{eq:Vsol} for $V_4$ according to the type of the solution. Since $|E|\le F$, the solutions with distinct denominators contribute at most $T_D(q)$ in absolute value, and those of types $4$, $31$, $211$ at most the quantity of Lemma~\ref{lem:coinc}. By Proposition~\ref{prop:D} and Lemmas~\ref{lem:coinc} and~\ref{lem:22},
\[
\big|V_4-3V_2^2\big|\ll_\epsilon h^{1+\epsilon}P^{176}+h(1+\log h)^{17}P^{35}+h(1+\log h)^2P^{20}\ll_\epsilon h^{1+2\epsilon}P^{176},
\]
and $\epsilon$ is arbitrary.
\end{proof}

\section{Sums of singular series}\label{sec:R4}

In this section $q>1$ is squarefree and $h\ge1$. For a tuple $\cD=(d_1,\dots,d_k)$ of integers, not necessarily distinct, and $J\subseteq\{1,\dots,k\}$, let $\nu_p(\cD_J)$ be the number of residue classes modulo $p$ occupied by the $d_i$, $i\in J$, and
\[
\Sg(\cD_J;q)=\prod_{p\mid q}\Big(1-\frac1p\Big)^{-|J|}\Big(1-\frac{\nu_p(\cD_J)}{p}\Big),\qquad\Sg_0(\cD;q)=\sum_{J\subseteq\{1,\dots,k\}}(-1)^{k-|J|}\Sg(\cD_J;q).
\]
For a tuple of distinct integers these are the quantities \eqref{eq:Sgq}, and $R_k(h;q)$ is, as in Section~\ref{sec:intro}, the sum of $\Sg_0(\cD;q)$ over the tuples of $k$ distinct integers in $[1,h]$. Let $n$ be uniformly distributed on $\Z/q\Z$, and for an integer $d$ put
\[
Y_d(n)=P\cdot1_{(n+d,q)=1}-1.
\]

\begin{lemma}\label{lem:Y}
For all integers $d_1,\dots,d_k$,
\[
\E\prod_{i=1}^{k}Y_{d_i}(n)=\Sg_0(\cD;q)=\sum_{\substack{q_1,\dots,q_k\mid q\\ q_i>1}}\ \prod_{i=1}^{k}\frac{\mu(q_i)}{\varphi(q_i)}\sum_{\substack{1\le a_i\le q_i,\ (a_i,q_i)=1\\ \sum_ia_i/q_i\in\Z}}e\Big(\sum_{i=1}^{k}\frac{a_id_i}{q_i}\Big).
\]
Consequently $V_k(q;h)=\sum_{1\le d_1,\dots,d_k\le h}\Sg_0(\cD;q)=\E\big(\sum_{d=1}^{h}Y_d(n)\big)^k$, and \eqref{eq:mV} holds.
\end{lemma}

\begin{proof}
By the Chinese remainder theorem,
\[
\E\prod_{i\in J}1_{(n+d_i,q)=1}=\prod_{p\mid q}\Big(1-\frac{\nu_p(\cD_J)}{p}\Big)=P^{-|J|}\,\Sg(\cD_J;q),
\]
and expanding the product of the $Y_{d_i}$ gives the first equality. For the second, let $c_r(m)$ be Ramanujan's sum. Since $c_p(m)=p-1$ if $p\mid m$ and $c_p(m)=-1$ otherwise,
\[
\sum_{r\mid q}\frac{\mu(r)}{\varphi(r)}\,c_r(m)=\prod_{p\mid q}\Big(1-\frac{c_p(m)}{p-1}\Big)=P\cdot1_{(m,q)=1}.
\]
Hence
\[
Y_d(n)=\sum_{1<r\mid q}\frac{\mu(r)}{\varphi(r)}\sum_{\substack{1\le a\le r\\(a,r)=1}}e\Big(\frac{a(n+d)}{r}\Big),
\]
and the expectation over $n$ of a product of such sums keeps exactly the terms with $\sum a_i/q_i\in\Z$. Summing over $d_i\in[1,h]$ gives \eqref{eq:Vk}; and $\sum_{d\le h}Y_d(n)$ is $P$ times the difference between the number of $m\in[1,h]$ with $(n+m,q)=1$ and $h/P$.
\end{proof}

\begin{lemma}\label{lem:identity}
With $V_j=V_j(q;h)$,
\begin{align*}
R_2(h;q)&=V_2-(P-1)h,\\
R_3(h;q)&=V_3-3(P-2)V_2+2(P-1)(P-2)h,\\
R_4(h;q)-3R_2(h;q)^2&=\big(V_4-3V_2^2\big)-6(P-2)V_3+(11P^2-36P+36)V_2\\
&\qquad-6(P-1)(P^2-3P+3)h.
\end{align*}
\end{lemma}

\begin{proof}
Put $W=\sum_{d=1}^{h}Y_d(n)$, so that $\E W^j=V_j$ by Lemma~\ref{lem:Y}; in particular $V_1=0$. Since $Y_d$ takes only the values $P-1$ and $-1$, for every integer $l\ge1$
\[
Y_d^{\,l}=B_l+A_lY_d,\qquad A_l=\frac{(P-1)^l-(-1)^l}{P},\qquad B_l=(-1)^l+A_l;
\]
thus $A_1=1$, $B_1=0$, $A_2=P-2$, $B_2=P-1$, $A_3=P^2-3P+3$, $B_3=(P-1)(P-2)$, $B_4=(P-1)(P^2-3P+3)$. By M\"obius inversion on the lattice of partitions of $\{1,\dots,k\}$, the indicator that $d_1,\dots,d_k$ are distinct is $\sum_\pi\mu(\pi)\,1_{d\ \text{constant on the blocks of}\ \pi}$, with $\mu(\pi)=\prod_{\beta\in\pi}(-1)^{|\beta|-1}(|\beta|-1)!$. For a partition $\pi$ with blocks of sizes $l_1,\dots,l_m$, Lemma~\ref{lem:Y} gives
\[
\sum_{\substack{d\in[1,h]^k\\ \text{constant on the blocks of}\ \pi}}\Sg_0(\cD;q)=\E\prod_{j=1}^{m}\Big(\sum_{d=1}^{h}Y_d^{\,l_j}\Big)=\E\prod_{j=1}^{m}\big(B_{l_j}h+A_{l_j}W\big).
\]
For $k=2$ the two partitions give $R_2(h;q)=V_2-B_2h$. For $k=3$: the partition into singletons gives $V_3$; the three partitions of type $2{+}1$, with $\mu(\pi)=-1$, give $B_2hV_1+A_2V_2=A_2V_2$ each; and the partition with one block, with $\mu(\pi)=2$, gives $B_3h$. Hence $R_3(h;q)=V_3-3A_2V_2+2B_3h$. For $k=4$: the partition into singletons gives $V_4$; the six partitions of type $2{+}1{+}1$, with $\mu(\pi)=-1$, give $B_2hV_2+A_2V_3$ each; the three of type $2{+}2$, with $\mu(\pi)=1$, give $B_2^2h^2+A_2^2V_2$ each; the four of type $3{+}1$, with $\mu(\pi)=2$, give $A_3V_2$ each; and the partition with one block, with $\mu(\pi)=-6$, gives $B_4h$. Hence
\[
R_4(h;q)=V_4-6(P-1)hV_2-6(P-2)V_3+3(P-1)^2h^2+\big(3(P-2)^2+8(P^2-3P+3)\big)V_2-6B_4h,
\]
and subtracting $3R_2(h;q)^2=3V_2^2-6(P-1)hV_2+3(P-1)^2h^2$ gives the lemma.
\end{proof}

The identity for $R_4(h;q)$ is the case $k=4$ of the general formula of \cite[Section~3.2]{BK}.

\begin{lemma}\label{lem:cumulant}
With $V_j=V_j(q;h)$ and $C_j=C_j(h;q)$ as in \eqref{eq:Cj},
\[
C_2=V_2-Ph,\qquad C_3=V_3-3PV_2+2P^2h,\qquad C_4=\big(V_4-3V_2^2\big)-6PV_3+11P^2V_2-6P^3h.
\]
Consequently
\[
V_4-3V_2^2=hP^3+7P^2C_2+6PC_3+C_4.
\]
\end{lemma}

\begin{proof}
The first formula is the first line of Lemma~\ref{lem:identity}. For the second, insert the first two lines of Lemma~\ref{lem:identity} in $C_3=R_3-6R_2+2h$: the coefficient of $V_2$ is $-3(P-2)-6=-3P$, and that of $h$ is $2(P-1)(P-2)+6(P-1)+2=2P^2$. For the third, insert the three lines of Lemma~\ref{lem:identity} in $C_4=(R_4-3R_2^2)-12R_3+36R_2-6h$: the coefficient of $V_3$ is $-6(P-2)-12=-6P$, that of $V_2$ is $(11P^2-36P+36)+36(P-2)+36=11P^2$, and that of $h$ is
\[
-6(P-1)(P^2-3P+3)-24(P-1)(P-2)-36(P-1)-6=-6(P-1)(P^2+P+1)-6=-6P^3.
\]
Finally, in $hP^3+7P^2C_2+6PC_3+C_4$ the coefficients of $V_3$, $V_2$ and $h$ are $6P-6P=0$, $7P^2-18P^2+11P^2=0$ and $P^3-7P^3+12P^3-6P^3=0$, and what remains is $V_4-3V_2^2$.
\end{proof}

\begin{remark}\label{rem:factorial}
Let $X$ be the number of $m\in[1,h]$ with $(n+m,q)=1$, so that $\sum_{d\le h}Y_d(n)=PX-h$, $\E X=h/P$ and $V_k=P^k\,\E(X-\E X)^k$. By the first display of the proof of Lemma~\ref{lem:Y}, the factorial moments of $X$ are $\E(X)_j=P^{-j}S_j$, where $S_j$ is the sum of $\Sg(\cD;q)$ over the tuples of $j$ distinct integers in $[1,h]$. Since $\Sg(\cD;q)=\sum_{J}\Sg_0(\cD_J;q)$ and $\Sg(\{d\};q)=1$, so that $R_1(h;q)=0$, one has $S_j=\sum_{i=0}^{j}\binom ji(h-i)_{j-i}R_i(h;q)$ with $R_0=1$. Inserting this in the expressions of the factorial cumulants $\kappa_{[j]}$ of $X$ in terms of its factorial moments, one finds $P\kappa_{[1]}=h$ and $C_j(h;q)=P^j\kappa_{[j]}$ for $j=2,3,4$. Lemma~\ref{lem:cumulant} is therefore the relation $\kappa_4=\kappa_{[4]}+6\kappa_{[3]}+7\kappa_{[2]}+\kappa_{[1]}$ between the fourth cumulant and the factorial cumulants of $X$, whose coefficients are Stirling numbers of the second kind. This remark is not used in the proofs.
\end{remark}

\begin{lemma}\label{lem:trunc}
Let $h\ge2$, let $q\ge1$ be squarefree, and let $\tilde q$ be the product of the primes $p\mid q$ with $p\le h^5$ ($\tilde q=1$ if there is none). For $k\in\{2,3,4\}$,
\[
\big|R_k(h;q)-R_k(h;\tilde q)\big|\ll h^{k-5}(1+\log h)^{k-1},
\]
and $R_k(h;1)=0$. Moreover $R_k(h)=R_k(h;q_0)+O\big(h^{k-5}(1+\log h)^{k-1}\big)$ for $q_0=\prod_{p\le h^5}p$.
\end{lemma}

\begin{proof}
Let $d_1,\dots,d_k\in[1,h]$ be distinct, $J\subseteq\{1,\dots,k\}$ and $j=|J|$. If $j\le1$, then $\Sg(\cD_J;q)=1$ for every $q$. Let $j\ge2$. A prime $p>h$ divides none of the differences $d_i-d_l$, so $\nu_p(\cD_J)=j$, and the factor of $p$ in $\Sg(\cD_J;q)$ is $e_p=(1-1/p)^{-j}(1-j/p)$. Since $(1-1/p)^j\ge1-j/p$ and $(1-1/p)^{-j}\ge1+j/p$, we have $1-j^2/p^2\le e_p\le1$. Hence $\Sg(\cD_J;q)=\Sg(\cD_J;\tilde q)\prod_{p\mid q,\,p>h^5}e_p$, and the product lies between $1-16\sum_{p>h^5}p^{-2}\ge1-16h^{-5}$ and $1$. Moreover the factors of the primes $p\le h$ are at most $(1-1/p)^{-j}(1-1/p)$, since $\nu_p(\cD_J)\ge1$, and those of the primes $p>h$ are at most $1$; so $\Sg(\cD_J;\tilde q)\le\prod_{p\le h}(1-1/p)^{-(j-1)}\ll(1+\log h)^{j-1}$ by Mertens' theorem; compare \cite[(40)--(45)]{MS04}. Therefore $|\Sg(\cD_J;q)-\Sg(\cD_J;\tilde q)|\ll h^{-5}(1+\log h)^{k-1}$, the same bound holds for $\Sg_0(\cD;q)-\Sg_0(\cD;\tilde q)$ with another constant, and summing over the at most $h^k$ tuples gives the first assertion. If $q=1$, every $\Sg(\cD_J;1)$ equals $1$, so $\Sg_0(\cD;1)=\sum_J(-1)^{k-|J|}=0$. For the last assertion, apply the first to $q=\prod_{p\le y}p$ with $y\ge h^5$, for which $\tilde q=q_0$, and let $y\to\infty$: then $\Sg(\cD_J;q)\to\Sg(\cD_J)$ for each of the finitely many $\cD_J$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
By Section~\ref{sec:intro} we may assume that $q$ is squarefree. The identity is Lemma~\ref{lem:cumulant}. Let $\tilde q$ be as in Lemma~\ref{lem:trunc} and $\tilde P=P(\tilde q)$. By Lemma~\ref{lem:trunc}, $R_3(h;q)$ and $R_4(h;q)$ change by $O(1)$ when $q$ is replaced by $\tilde q$, and $R_2(h;q)$ by $O(h^{-3}(1+\log h))$. By \eqref{eq:Cj}, $C_2$ and $C_3$ change by $O(1)$, and, since $R_2(h;q)^2-R_2(h;\tilde q)^2=\big(R_2(h;q)-R_2(h;\tilde q)\big)\big(R_2(h;q)-R_2(h;\tilde q)+2R_2(h;\tilde q)\big)$, $C_4$ changes by $O\big(1+h^{-3}(1+\log h)|R_2(h;\tilde q)|\big)$. It therefore suffices to prove the bounds of the theorem for $\tilde q$ in place of $q$, together with $R_2(h;\tilde q)\ll h(1+\log h)^2$.

If $\tilde q=1$, then $R_k(h;1)=0$ by Lemma~\ref{lem:trunc}, and $C_2(h;1)=-h$, $C_3(h;1)=2h$, $C_4(h;1)=-6h$. Let $\tilde q>1$. By Mertens' theorem $\tilde P\le\prod_{p\le h^5}(1-1/p)^{-1}\ll1+\log h$. By \eqref{eq:Vsol} for $k=2$, Lemma~\ref{lem:F}(iii) and Lemma~\ref{lem:euler}(ii), $0\le V_2(\tilde q;h)\le\sum_{d\mid\tilde q}\varphi(d)^{-2}\,6dh\le6h\tilde P^2$; by Proposition~\ref{prop:U3}, $|V_3(\tilde q;h)|\le U_3(\tilde q)\ll h(1+\log h)^{16}\tilde P^{32}$; and by Proposition~\ref{prop:old}, $|V_4(\tilde q;h)-3V_2(\tilde q;h)^2|\ll_\epsilon h^{1+\epsilon}\tilde P^{176}$. Lemma~\ref{lem:cumulant} for $\tilde q$ gives
\begin{align*}
|C_2(h;\tilde q)|&\le V_2+\tilde Ph\le7h\tilde P^2\ll h(1+\log h)^2,\\
|C_3(h;\tilde q)|&\le|V_3|+3\tilde PV_2+2\tilde P^2h\ll h(1+\log h)^{48},\\
|C_4(h;\tilde q)|&\le|V_4-3V_2^2|+6\tilde P|V_3|+11\tilde P^2V_2+6\tilde P^3h\ll_\epsilon h^{1+\epsilon}(1+\log h)^{176}+h(1+\log h)^{49},
\end{align*}
with $V_j=V_j(\tilde q;h)$, and $R_2(h;\tilde q)=C_2(h;\tilde q)+h\ll h(1+\log h)^2$. Since $\epsilon$ is arbitrary, the bounds for $C_2$, $C_3$, $C_4$ follow.

Finally let $L=1+\log h$. Considering the cases $P\ge L^2$ and $P<L^2$, and $P\ge L^{24}$ and $P<L^{24}$, we have $P^2L^2\le P^3+L^6$ and $PL^{48}\le P^3+L^{72}$. The identity and the bounds for the $C_j$ therefore give $|V_4-3V_2^2|\ll_\epsilon hP^3+hL^{72}+h^{1+\epsilon}\ll_\epsilon hP^3+h^{1+\epsilon}$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:moments}]
By \eqref{eq:mV}, $m_4-3m_2^2/q=qP^{-4}(V_4-3V_2^2)$, and $qP^{-1}=\varphi(q)$. Apply the last assertion of Theorem~\ref{thm:main}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:R4}]
Let $h\ge2$ and $q_0=\prod_{p\le h^5}p$. By \eqref{eq:Cj} and Theorem~\ref{thm:main},
\begin{gather*}
R_2(h;q_0)=C_2(h;q_0)+h\ll h(1+\log h)^2,\\
R_3(h;q_0)=C_3(h;q_0)+6C_2(h;q_0)+4h\ll h(1+\log h)^{48},\\
R_4(h;q_0)-3R_2(h;q_0)^2=C_4(h;q_0)+12R_3(h;q_0)-36R_2(h;q_0)+6h\ll_\epsilon h^{1+\epsilon}.
\end{gather*}
By Lemma~\ref{lem:trunc}, $R_4(h)=R_4(h;q_0)+O(1)$ and $R_2(h)=R_2(h;q_0)+O(h^{-3}(1+\log h))$, so that $R_2(h)^2=R_2(h;q_0)^2+O(1)$. Hence $R_4(h)-3R_2(h)^2\ll_\epsilon h^{1+\epsilon}$. The second assertion follows from the formula for $R_2(h)$ in \eqref{eq:MS2}.
\end{proof}

\section{Remarks}\label{sec:remarks}

\begin{proposition}\label{prop:P3}
For every integer $h\ge1$ and every squarefree $q>1$,
\[
V_4(q;h)-3V_2(q;h)^2=h\,P^3+O_h(P^2).
\]
In particular, for fixed $h$, no bound of the form $O(P^{c})$ with $c<3$ holds uniformly in $q$.
\end{proposition}

\begin{proof}
Let $n$ be uniform on $\Z/q\Z$ and $X$ the number of $m\in[1,h]$ with $(n+m,q)=1$. By Lemma~\ref{lem:Y}, $V_k=P^k\,\E(X-h/P)^k$, and $\E X=h/P$. For distinct $d,d'\in[1,h]$ the probability that $n+d$ and $n+d'$ are both prime to $q$ is $\prod_{p\mid q}(1-\nu_p/p)$ with $\nu_p=1$ if $p\mid d-d'$ and $\nu_p=2$ otherwise; the factor is at most $(1-1/p)^2$ when $\nu_p=2$, and equals $(1-1/p)^2\,p/(p-1)$ when $\nu_p=1$, which occurs only for $p<h$. Hence $\E X(X-1)\le h^2c_hP^{-2}$ with $c_h=\prod_{p<h}p/(p-1)$. Since $X$ is an integer in $[0,h]$, $0\le X^j-X\le(j-1)h^{j-2}X(X-1)$ for $2\le j\le4$, so $\E X^j=h/P+O_h(P^{-2})$ for $1\le j\le4$. Expanding $\E(X-h/P)^k$ for $k=2$ and $k=4$, the term $\E X^k$ is $h/P+O_h(P^{-2})$ and all others are $O_h(P^{-2})$. Thus $V_k=hP^{k-1}+O_h(P^{k-2})$ for $k=2,4$.
\end{proof}

The exponent $1$ of $h$ in Theorem~\ref{thm:main} cannot be lowered either, even when $P$ is bounded.

\begin{proposition}\label{prop:sharph}
Let $h\ge1$ be an integer and $y\ge2$ a real number, let $q>1$ be a squarefree integer all of whose prime factors exceed $\max(h,y)$, and $\pi=1/P$. Then
\[
V_4(q;h)-3V_2(q;h)^2=hP^3(1-\pi)\big(1-6\pi(1-\pi)\big)+556\,\theta\,\frac{P^4h^4}{y}\qquad(|\theta|\le1).
\]
For all such $h$ and $y$ there is such a $q$ with $2\le P<2+4/y$; if moreover $y\ge10^6h^4$, then $V_4(q;h)-3V_2(q;h)^2\le-h$. In particular no bound of the form $|V_4-3V_2^2|\le Ch^{\vartheta}P^{c}$ with $\vartheta<1$ holds for all $q$ and $h$.
\end{proposition}

\begin{proof}
Let $n$ and $X$ be as in the proof of Proposition~\ref{prop:P3}, so that $V_4-3V_2^2=P^4\kappa_4(X)$, where $\kappa_4(X)=\E(X-\E X)^4-3\big(\E(X-\E X)^2\big)^2$ is the fourth cumulant. Since every prime factor of $q$ exceeds $h$, distinct $d_1,\dots,d_j\in[1,h]$ are distinct modulo every $p\mid q$, so the probability that all $n+d_i$ are prime to $q$ is $\prod_{p\mid q}(1-j/p)$. Hence the factorial moments of $X$ are
\[
f_j=\E(X)_j=(h)_j\prod_{p\mid q}\Big(1-\frac jp\Big)=(h)_j\,\pi^j(1+\eta_j),\qquad\eta_j=\prod_{p\mid q}\Big(1-\frac1p\Big)^{-j}\Big(1-\frac jp\Big)-1.
\]
Here $\eta_1=0$, and for $2\le j\le h$ the inequalities $1-j^2/p^2\le(1-1/p)^{-j}(1-j/p)\le1$ of the proof of Lemma~\ref{lem:trunc} give $-2j^2/y\le\eta_j\le0$, since $\sum_{p>y}p^{-2}\le2/y$; for $j>h$ both sides vanish, and we put $\eta_j=0$. The numbers $(h)_j\pi^j$ are the factorial moments of the binomial law with parameters $h$ and $\pi$, whose fourth cumulant is $h\pi(1-\pi)(1-6\pi(1-\pi))$. The fourth cumulant is a polynomial in the factorial moments: $\kappa_4=\kappa_{[4]}+6\kappa_{[3]}+7\kappa_{[2]}+\kappa_{[1]}$ with $\kappa_{[1]}=f_1$, $\kappa_{[2]}=f_2-f_1^2$, $\kappa_{[3]}=f_3-3f_2f_1+2f_1^3$ and $\kappa_{[4]}=f_4-4f_3f_1-3f_2^2+12f_2f_1^2-6f_1^4$. Since $0\le(h)_a\pi^a\le h^a$ and $|\prod_i(1+\eta_{a_i})-1|\le\sum_i|\eta_{a_i}|$, a monomial $\prod_if_{a_i}$ with $\sum_ia_i=j$ differs from its binomial value by at most $h^j\sum_i|\eta_{a_i}|$. Hence $\kappa_{[2]}$, $\kappa_{[3]}$, $\kappa_{[4]}$ differ from their binomial values by at most $8h^2/y$, $42h^3/y$ and $248h^4/y$, and $\kappa_4(X)$ by at most $(248+6\cdot42+7\cdot8)h^4/y=556h^4/y$. This proves the formula.

Let $p_1<p_2<\cdots$ be the primes exceeding $\max(h,y)$. Since $\sum_p1/p$ diverges, there is a least $r$ with $\prod_{i\le r}(1-1/p_i)^{-1}\ge2$; for $q=p_1\cdots p_r$ we have $2\le P<2p_r/(p_r-1)\le2+4/y$, because $p_r-1>y-1\ge y/2$. If $y\ge10^6h^4$, then $P<3$ and $\pi\in[\frac13,\frac12]$; there $1-\pi\ge\frac12$, $6\pi(1-\pi)-1\ge\frac13$ and $\pi^{-3}\ge8$, so the main term is at most $-\frac43h$, while the error term is at most $556\cdot81\cdot10^{-6}<0.05$. Hence $V_4-3V_2^2\le-\frac43h+0.05\le-h$.
\end{proof}

As $y\to\infty$ with $h$ fixed, $P\to2$ for these moduli and $V_4-3V_2^2\to-2h$.

\begin{remark}\label{rem:prime}
Let $q=p$ be prime. The moments have period $p$ in $h$; for $0\le h<p$ and $u=(h/p)(1-h/p)$ the number of reduced residues in an interval of length $h$ is $h-1$ with probability $h/p$ and $h$ otherwise, so $m_2/p=u$, $m_4/p=u(1-3u)$ and $V_4-3V_2^2=(1-1/p)^{-4}u(1-6u)$, which is at most $2$ in absolute value. The bounds of Proposition~\ref{prop:old} and Theorem~\ref{thm:main} are far from this, because the estimates \eqref{eq:Tb} and \eqref{eq:Tc} are sums over all squarefree denominators below a power of $h$ and do not depend on $q$.
\end{remark}

\begin{remark}
The factor $h^\epsilon$ in Theorem~\ref{thm:fractions} comes from the divisor bound for the number of $(a,q)$ that give the same point $X$. If $X=d\,x$ with $x$ primitive and $y_i$ is the greatest common divisor of the $x_j$, $j\ne i$, then $a_i$ divides $dy_i$, so the number of these $(a,q)$ is at most $16\,\tau(d)^4\prod_i\tau(y_i)$. A bound $\sum\prod_i\tau(y_i)\ll B(\log B)^{O(1)}$ for the sum over the primitive points of $U$ of height at most $B$ would therefore give a power of $\log B$ in Theorem~\ref{thm:fractions} and a power of $\log h$ in \eqref{eq:Tc}. We have not been able to prove such a bound. To obtain a power of $\log h$ in the bound for $C_4(h;q)$ in Theorem~\ref{thm:main} one would need in addition a form of Lemma~\ref{lem:three} with the weight $3^{\omega(q_3)}$, for use in \eqref{eq:Tb}.
\end{remark}

\begin{remark}
We record some numerical observations; they are not used in the proofs. (i) The quantity $V_4-3V_2^2$ was computed from exact formulae, in multiple-precision arithmetic, for the products $q$ of the primes up to $y$, $y\le10^7$, with $2\le h\le1024$, and for various other moduli; in all cases $|V_4-3V_2^2|\le0.57\,hP^3$, the largest quotient occurring at $h=2$ for the largest $y$. By Proposition~\ref{prop:P3} the quotient tends to $1$ for fixed $h$ as $P\to\infty$. (ii) From computed values of $R_2(h)$ and $R_4(h)$ for $4\le h<5000$, and from a second, independent computation for $h\le6000$ (the two agree to three digits for the quotient below), the difference $R_4(h)-3R_2(h)^2$ is negative throughout, and for $100\le h\le6000$ its quotient by $h(\log h)^3$ varies from $-9.9$ at $h=100$ to $-8.97$ at $h=6000$. For the connected sum $C_4(h)$ of \eqref{eq:Cj}, formed with the full singular series, the quotient $C_4(h)/(h(\log h)^3)$ decreases in absolute value from $17.8$ at $h=100$ to $12.6$ at $h=6000$. This is compatible with Theorem~\ref{thm:main}, Corollary~\ref{cor:R4} and the order $h(\log h)^3$; in this range, however, the ratio of $h(\log h)^3$ to $h^{3/2}$ stays between $8.5$ and $10.8$, so that the data do not distinguish the two orders, and we make no conjecture. The terms $(11P^2-36P+36)V_2$ and $6(P-1)(P^2-3P+3)h$ of Lemma~\ref{lem:identity} are individually of order $h(\log h)^3$ for $q=\prod_{p\le h^5}p$.
\end{remark}

\subsection*{Use of AI tools}
This work was carried out with AI tools under the author's direction. The reading of the sources, the derivations, the exact computations, the Lean formalization and the drafting of this paper were done with Anthropic's Claude models (Claude Fable~5.2 and Claude Opus~5.5, in Claude Code). A model from another family (OpenAI Codex) was also used to check selected derivations. The statements described as formalized have been checked by the Lean kernel. The Lean formalization is publicly available at \url{https://github.com/nouar-nour-eddine/fourth-moment-lean4}. It has passed Palomar's mechanical verification (Comparator, with both the Lean and nanoda kernels); the automated editorial review is pending. Any remaining errors are the author's responsibility, and corrections are welcome.

\end{document}